\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=29mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\pcp}{\mathrm{PCP}}
\newcommand{\ep}{\varepsilon}
\title{From Five Pairs to Four in the\\Post Correspondence Problem}
\hypersetup{pdftitle={From Five Pairs to Four in the Post Correspondence Problem},
 pdfauthor={Vesa Halava, Turlough Neary, Ville Salo}}
\newcommand{\email}[1]{\href{mailto:#1}{\texttt{\footnotesize #1}}}
\author{\begin{tabular}{@{}c@{\quad}c@{\quad}c@{}}
Vesa Halava$^{1}$ & Turlough Neary & Ville Salo$^{1}$\\
\email{vesa.halava@utu.fi} & \email{turloughneary@gmail.com} & \email{vosalo@utu.fi}\\[6pt]
\multicolumn{3}{c}{\small $^{1}$Department of Mathematics, University of Turku, Finland}
\end{tabular}}
\date{\small Preliminary version, 23 December 2026\\
\itshape Some proofs are given in outline.}
\begin{document}
\maketitle
\begin{abstract}
We prove that the Post correspondence problem is undecidable for four
distinct pairs of nonempty binary words. We construct binary tag systems
in which the last letter of every block to be deleted is known in advance.
This allows one pair to read two consecutive letters across a block
boundary. The same pairs that simulate the tag system then suffice to
complete the correspondence.
\end{abstract}

\section{Introduction}
The Post correspondence problem, introduced by Post in 1946~\cite{post},
is to decide, for a given list of pairs of words $(u_i,v_i)$,
$1\le i\le k$, whether
\[
 u_{i_1}u_{i_2}\cdots u_{i_n}=v_{i_1}v_{i_2}\cdots v_{i_n}
\]
for some $n\ge1$ and $i_1,\ldots,i_n\in\{1,\ldots,k\}$. We denote
the restriction to lists of $k$ pairs by $\pcp(k)$. An injective binary
coding of the letters preserves the solutions and the number of pairs.
How small can we make the list and still have an undecidable problem?

For one pair the problem is immediate. Ehrenfeucht, Karhum\"aki and
Rozenberg~\cite{two} proved decidability for two pairs. Halava, Harju and
Hirvensalo~\cite{hhh} later gave a shorter proof of decidability for
the generalized Post correspondence problem over a binary domain
alphabet. Taking the initial and final words to be empty gives
$\pcp(2)$, with one pair for each domain letter.

In the other
direction, Claus~\cite{claus} reduced the word problem for semi-Thue
systems with $n$ rules to $\pcp(n+4)$. The three-rule result of
Matiyasevich and S\'enizergues~\cite{ms} thus gives undecidability for
seven pairs. Neary~\cite{neary} obtained five pairs by simulating cyclic
tag systems with binary tag systems. We prove the following result.

\begin{theorem}\label{main}
$\pcp(4)$ is undecidable.
\end{theorem}

Halava and Salo~\cite{hs} also proved Theorem~\ref{main}. Both
constructions simulate a cyclic tag system by a binary tag system,
but the way in which the fourth pair suffices is essentially different.
Halava and Salo use two equal-length encodings of each block. By
choosing between them they prescribe letters at selected positions
in the production word and thereby force every match to start with
the intended initial word. Here we prescribe a letter at the end of
\emph{every block deleted during the computation}. This lets us use
the same pair both in an ordinary step and at the end of a match.

In the five-pair construction the whole cyclic program is written in
one word $U$. The two rules are $b\to b$ and $c\to U$. One pair starts
the computation and also implements the second rule. Three more pairs
implement the first rule and the deletion of either letter. What is
left for the fifth pair to do? It closes the match when the tag word
has become a single $b$.

We follow the presentation of $\pcp(5)$ in~\cite{five}. We arrange
that the $\beta$th letter of every word on which a step is possible is
$b$, where $\beta$ is the deletion number. We can then postpone reading
this letter until we know the first letter of the next block. In
particular, two consecutive $b$'s can be read together. This observation
also suggests which word to aim for at termination. A final incomplete
block of $\beta-1$ letters $b$ will supply exactly the letters needed
to finish the match.

The computable reduction and Theorem~\ref{main} have been formalized
in Lean~4~\cite{lean4}. The formalization uses the cyclic program
from Halava's formalization of $\pcp(5)$~\cite{lean5}. We describe
below which properties of that program carry over and where the
four-pair construction requires a new argument.

\section{The restricted binary tag systems}
A step on a word $aXy$, where $a$ is a letter and $|aX|=\beta$,
gives $y\varphi(a)$. A word of length less than $\beta$ is terminal.
We write $v[i:]$ for the suffix obtained by removing the first $i$
letters. Positions are numbered from zero.

\begin{lemma}\label{tag}
Halting is undecidable for the following family of binary tag systems.
The rules are $\varphi(b)=b$, $\varphi(c)=U$, and the initial word is
$U[\beta:]$. Here $U$ begins with $c$, ends with $b$ and has $U[\beta-1]=b$.
Every reachable nonterminal word has $b$ at position $\beta-1$.
The only possible terminal word is $b^{\beta-1}$.
\end{lemma}

\subsection{The cyclic halt signal}
A cyclic tag system has a list $\alpha_0,\ldots,\alpha_{p-1}$ of binary
words. At index $m$ it deletes the first bit and appends $\alpha_m$
if this bit was $1$. In either case it advances to $m+1$ modulo $p$.
We say that instruction $h$ \emph{fires} if it reads a $1$.

We recall the part of the cyclic simulation needed in the proof.
We may fix the program and $0<h<p$, with $\alpha_0\ne\ep$, and
effectively encode inputs as nonempty words $w$ starting at index zero.
It is undecidable whether $h$ fires. In the absence of a firing the
computation continues indefinitely. Moreover, if the first firing is
at $(h,1r)$, then starting at $(h+1\bmod p,rv)$, for \emph{any} $v$,
there is no firing during the next $|r|$ steps.

Here is the idea of the restriction. Use the cyclic simulation of a
fixed universal machine based on Neary and Woods~\cite{nw} and the halt
signal of~\cite{five}. We use the version of the cyclic program
with the counter doubling rule of~\cite{lean5}. Tape symbols and counter symbols are represented
by blocks. The position of a $1$ selects an appendant, and successive
sweeps of the counter locate the scanned tape symbol. Start with at
least two tape cells, padding with blanks, and round the counter size
up to a power of two. When the counter must double, each of the two
possible marked cases must produce two counter objects. The initial
instruction produces a nonempty tape block. This last detail matters
when we shorten a track at index zero below.

Reserve the position $h$ for the final state. The simulation invariant
is that each ordinary sweep avoids this position on a $1$ and the
required sweeps return the encoding of the next configuration.
On entry to the final state the queue at index zero has the form
\[
 0^h1\,0^{p-h-1}V.
\]
The remaining tape and counter blocks in $V$, including marked counter
blocks, have zero at each visit to $h$. Thus the first $h$ zeros bring
us to the signal, and $r=0^{p-h-1}V$. While $r$ is read, the choice of
$v$ cannot affect any head bit. This explains the precise endpoint of
the assertion. The very next bit after $r$ may belong to $v$.

\subsection{Writing the program in one production}
Put $\beta=20p$, $n=|w|$ and choose $s\equiv1\pmod{\beta-1}$ larger than
$21p$, $21n+\beta$ and every $21|\alpha_m|$. Put $t=s-21n-\beta+4$.
The $i$th track of $U$ is the word
$T_i=U[i]U[i+\beta]\cdots U[i+(s-1)\beta]$.
Prescribing all tracks determines the word of length $s\beta$.

We use the following short words and their images under $\varphi$.
\[
\begin{array}{c|c|c}
 &\text{short word}&\text{block}\\ \hline
\text{padding}&e=b^8cb^{12}&E=b^8Ub^{12}\\
0&q_0=b^{12}cb^8&X_0=b^{12}Ub^8\\
1&q_1=b^{16}cb^4&X_1=b^{16}Ub^4
\end{array}
\]
Extend $q$ and $X$ by concatenation. A copy of $U$ alone is neutral.
For nonempty $y$ write \( {}^{-}y \) and $y^-$ for deletion of the first
and last letter, respectively. Let $z_m=(4-20m)\bmod\beta$ and
$j_a(m)=\beta-20m+4-a$ for $a=8,12,16$.
Table~\ref{tracks} specifies the tracks. All others are $b^s$.

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
$i$ & condition & $T_i$\\ \midrule
$0$ && $cb^{\beta-4}c^t q(w)^-$\\
$z_m$ & $0\le m<p$ & $c^s$\\
$j_8(m),j_{12}(m)$ & $m=0$ & \( {}^{-}(e^p)c^{s-21p+1} \)\\
$j_8(m),j_{12}(m)$ & $m>0$ & $e^pc^{s-21p}$\\
$j_{16}(m)$ & $m=0$ & \( {}^{-}q(\alpha_0)c^{s-21|\alpha_0|+1} \)\\
$j_{16}(m)$ & $m>0,\ m\ne h$ & $q(\alpha_m)c^{s-21|\alpha_m|}$\\
$j_{16}(h)$ && $bbc^{s-2}$\\ \bottomrule
\end{tabular}
\caption{Tracks of the production $U$. Each row has length $s$.}\label{tracks}
\end{table}

The five families have distinct residues modulo $20$. In particular,
only positions divisible by four can contain $c$. The first letter
is $c$ and the last is $b$.

In~\cite{five} the deletion number is $10p$, the offsets are
$(1-10m)\bmod 10p$ and the three leading runs have lengths $4,6,8$.
There a shift by one selects tracks containing only $b$'s. Here we
need to change tracks while keeping the number of $b$'s read between
successive $c$'s even. We therefore leave room for a shift by two.

\subsection{Initialization and ordinary steps}
Suppose the first position read in a block is $z$. In the next block
the offset is $z-d\bmod\beta$, where $d$ is the length of the first
block. Thus $U$ preserves $z_m$, and each of $E,X_0,X_1$ takes
$z_m$ to $z_{m+1\bmod p}$. A group $E^p$ preserves the program index.

The input track in~\cite{five} is the last track. Here the initial
word starts one full deletion into track zero. Its $s-1$ reads produce
\[
 b^{\beta-4}U^t X(w)^-.
\]
The next read deletes the initial run of $b$'s and four letters of the
first $U$. It appends the missing final $b$ of $X(w)$. Traversing the
$t$ neutral copies now gives $(X(w)U^{st})[4:]$, as required for index
zero. This calculation explains both ends of the input track.

When a block $b^aUb^{20-a}$ is entered at $z_m$, the track inside $U$
is $j_a(m)$. For $m>0$ we have $z_m\ge24$ and exactly the $s$ letters
of this track are read. For $m=0$ we first read the $b$ at position
four, then the $s$ track letters. This restores the omitted initial
$b$ in Table~\ref{tracks}. Each traversal is legal even at a crossing
into the next block. Before the last read the preceding $s-1$ or more
reads have already appended at least $\beta$ letters.

Write $\delta=1$ for $m=0$ and $\delta=0$ otherwise. We obtain
\[
\begin{array}{c|l}
\text{block traversed}&\text{word appended}\\ \hline
U&U^s\\
E,\ X_0&E^p U^{s-21p+\delta}\\
X_1,\ m\ne h&X(\alpha_m)U^{s-21|\alpha_m|+\delta}\\
X_1,\ m=h&bbU^{s-2}.
\end{array}
\]
In the five-pair proof every ordinary bit produces a group $E^p$
before its output. Here a $1$ produces its output directly. In
particular an empty appendant at positive index produces only neutral
copies. At index zero this would leave no initial $b$ to remove, which
is why we required $\alpha_0\ne\ep$. For the cyclic program
of~\cite{lean5}, unfolding instruction zero gives the tape block
$\mathtt{tape}\ N\ 5$ of length $p$, where $N$ denotes the
machine parameter. This additional check is made in~\cite{lean4}
(\texttt{repaired\_zero\_nonempty}).

To see why the padding does not change the computation, let $W$
be a concatenation of $U,E^p,X_0,X_1$. Define $\pi(W)$ by erasing
$U$ and $E^p$ and replacing $X_i$ by $i$. We represent the cyclic
configuration $(m,v)$ by $W[z_m:]$ with $\pi(W)=v$. The offset records
how much of the first block the preceding deletion has already removed.

Suppose $v=ir$ and write $W=S X_i T$, where $S$ consists of neutral
copies and complete padding groups. Traversing $S$ leaves the index
unchanged. Indeed each $E$ advances it once, so a group of $p$ such
blocks returns to the original index. Each group produces only complete
padding groups and neutral copies. If $S'$ denotes their combined output,
the queue is now $(X_i T S')[z_m:]$. In particular the new padding lies
behind the bit we intend to read.

Let $P$ be the output of $X_i$ in the table above. Unless the signal
fires, the next queue is $(T S' P)[z_{m+1\bmod p}:]$ and
\[
 \pi(T S' P)=
 \begin{cases}
 r & i=0,\\
 r\alpha_m & i=1.
 \end{cases}
\]
This proves the induction step even when $T$ has no bits left.
Initialization supplies the base case. Each simulated step takes a
finite positive number of tag steps, so an infinite cyclic computation
gives an infinite tag computation.

\subsection{The signal and the last block}
At the first firing the word appended is $bbU^{s-2}$. The bits still
ahead of it form $r$. Here we use two facts from the Lean proof
of $\pcp(5)$~\cite{lean5}. The theorem
\texttt{every\_first\_firing\_residual} gives safety for the old bits
after the first firing. By \texttt{residual\_safety\_any\_suffix}
we may change the word behind them. This is precisely the freedom
we need when we replace the ordinary output by a halt signal.
Thus we exclude a
second firing while these bits pass. Any remaining padding also
passes without firing. Consequently the word now has the form
\[
 (bbU^{s-2}V)[z_m:]=(U^{s-2}V)[z_m-2:]
\]
for some index $m$ and concatenation $V$ of ordinary and neutral blocks.
The two initial letters have done their work even if neither was read.

In~\cite{five} the signal $bU^{s-1}$ changes an odd offset to an even
one. Here $z_m-2\equiv2\pmod4$. All block lengths and all runs flanking
an internal $U$ have lengths divisible by four. Thus every remaining
read of the old word sees $b$. For an old word of length $L$ the queue
after $k$ such steps has length $L-k(\beta-1)$. While $k\beta<L$
this is at least $\beta$ for $k\ge\beta-1$, and the same follows for
smaller $k$ from $L\ge\beta(\beta-1)$. We therefore reach a word of
$b$'s alone, which shortens by $\beta-1$ per step.

The initial length and both length changes are divisible by $\beta-1$.
Since both productions are nonempty, the terminal length is $\beta-1$.
The corresponding residue in~\cite{five} is one.

\subsection{The letter at the deletion boundary}
It remains to check the assertion of Lemma~\ref{tag} that is essential
for four pairs. We claim that every $c$ is read at even queue length.
A $b$-step reverses length parity and a $c$-step preserves it. The
initial length is even. The actual sequence of heads in each complete
ordinary traversal is a concatenation of $bb$ and $c$. At index zero we must
include the extra leading $b$. At initialization we must include the
read restoring the final $b$. The signal begins with two $b$'s, and
after the shift there are no further $c$-reads. This proves the claim
also for prefixes ending inside a traversal.

Initially all odd positions contain $b$. Deleting $\beta$ letters
preserves this property. Appending $b$ always preserves it, and whenever
we append $U$ the retained suffix has even length by the claim. Thus
all odd positions still contain $b$, in particular position $\beta-1$.
This completes the proof sketch of Lemma~\ref{tag}.

\section{The PCP(4) instance}
Write $U=cu b$, put $B=10^\beta$ and encode letters by
$\langle b\rangle=B$, $\langle c\rangle=1$. Extend this notation to
words. The four pairs, in the order (upper word, lower word), are
\[
\begin{array}{c|cc}
 &\text{upper}&\text{lower}\\ \hline
 A&1&1\langle u\rangle10\\
 D&BB&010\\
 C&1&0\\
 F&B&0
\end{array}
\]
In the notation of~\cite{five}, $C$ and $F$ are the deletion pairs
$C_-$ and $B_-$. The name $F$ here denotes the deletion of a $b$.
The five-pair simulation uses $(B,110)$ to produce a $b$ and
$(B1^L,1^L)$ to close the match. We replace these two functions by
the pair $D$ together with the existing deletions. The initial zero
of its lower word completes the preceding codeword.

\begin{lemma}
If the tag system of Lemma~\ref{tag} halts, the four pairs have a solution.
\end{lemma}
\begin{proof}[Proof sketch]
Put $Z=0^{\beta-1}$. Represent a queue $yb$ by the unmatched suffix
of the lower word
\[
 R(y)=B\langle y\rangle1Z.
\]
The final $b$ lacks one zero, and a complete $B$ waits at the front.
Write $L(X)$ for the sequence replacing each $b$ in $X$ by $F$ and
each $c$ by $C$. Its lower word is $0^{|X|}$.

Write $U=cXbYb$ with $|X|=\beta-2$. The upper and lower words of
$A L(X)$ are respectively
\[
 1\langle X\rangle
 \quad\text{and}\quad
 1\langle X\rangle B\langle Y\rangle 1Z.
\]
Cancellation leaves $R(Y)$, representing the initial queue $Yb$.
Every subsequent queue ends in $b$ since both productions do.
Now write a live queue
as $aXbY$ with $|X|=\beta-2$. Lemma~\ref{tag} supplies the displayed
$b$. The two cases are
\[
\begin{array}{c|c|c|c}
a&\text{pairs}&\text{lower word added}&\text{new queue}\\ \hline
 b&D L(X)&01Z&Yb\\
 c&F A L(X)&01\langle u\rangle1Z&YU .
\end{array}
\]
In the first case $D$ consumes the waiting $B$ and the head $B$.
In the second $F$ consumes the waiting $B$ and $A$ consumes the head
$1$. After $L(X)$ the boundary $b$ supplies the next waiting $B$.
For clarity, suppose first that $Y=yb$. Before the step the unmatched
suffix is $B\langle a\rangle\langle X\rangle R(y)$. The upper word
of the chosen sequence cancels the prefix through $\langle X\rangle$.
Appending its lower word leaves, respectively,
\[
\begin{aligned}
 R(y)\,01Z &= B\langle y\rangle B1Z=R(yb),\\
 R(y)\,01\langle u\rangle1Z
 &= B\langle y\rangle B1\langle u\rangle1Z=R(ybcu).
\end{aligned}
\]
Both identities use $1Z0=B$. The represented words are therefore
$ybb$ and $ybcu b$, as required.

The case $Y=\ep$ deserves separate attention. The boundary $b$ is
now the last letter of the queue, so only $1Z$ remains after the
cancellation. The first zero on the lower side completes this very
letter. Thus $1Z\,01Z=B1Z=R(\ep)$ in the first case, and
$1Z\,01\langle u\rangle1Z=B1\langle u\rangle1Z=R(cu)$ in the second.
These represent $b$ and $U$, respectively.

At termination the suffix is $R(b^{\beta-2})=B^{\beta-1}1Z$.
Append $D F^{\beta-1}$. Its upper word is $B^{\beta+1}$ and
\[
 B^{\beta-1}1Z\cdot010\,0^{\beta-1}=B^{\beta+1}.
\]
This is where the terminal length $\beta-1$ is used.
\end{proof}

\section{The converse}
\begin{lemma}
Every nonempty match of the four pairs implies halting.
\end{lemma}
\begin{proof}[Proof sketch]
In the five-pair proof one can single out the long closing pair.
Here the last $D$ looks exactly like any earlier $D$. We instead
read the entire equality, counting zeros between successive ones.

Only $A$ can start a match. Call $A,D$ controls. Every nonempty run
of zeros in the upper word has length $\beta$, including a run at
the end. On the lower side each control ends in $10$, each deletion
contributes one zero, and $D$ begins with a zero. Consequently the
number of deletions following a control is forced to be
\[
 \begin{cases}
 \beta-1 &\text{before an }A,\\
 \beta-2 &\text{before a }D,\\
 \beta-1 &\text{after the last control}.
 \end{cases}
\]
In particular we must count the first zero of the next $D$ with the
preceding control. Its remaining $10$ starts the next codeword.

The code is uniquely decipherable since a zero following a $1$ forces
the full run of $\beta$ zeros. Number the controls from $0$ to $N-1$.
The lower word decodes to
\[
 Q=U P_1\cdots P_{N-1},\qquad
 P_i=U\ \text{for }A,\quad P_i=b\ \text{for }D.
\]
On the upper side assign the first $b$ of each $D$ to the preceding
block and its second $b$ to the new block. The three counts above
give exactly $N$ blocks of length $\beta$. Hence $|Q|=N\beta$ and
$Q[i\beta]$ selects $P_i$.

One point remains. A letter at position $i\beta$ in the completed
word $Q$ might appear to come from a production yet to be made.
To rule this out, put $Q_i=U P_1\cdots P_{i-1}$ for $1\le i\le N$.
After the initial deletion the queue is $Q_1[\beta:]$. Suppose that
before step $i<N$ the queue is $Q_i[i\beta:]$. If it is short we
are done. Otherwise $|Q_i|\ge(i+1)\beta$, so its head $Q[i\beta]$
already belongs to $Q_i$. The control therefore selects the actual
production $P_i$, and the next queue is
\[
 Q_i[(i+1)\beta:]\,P_i=Q_{i+1}[(i+1)\beta:].
\]
If no short queue occurred, induction would give $Q_N[N\beta:]=\ep$.
This is impossible since the initial queue and both productions are
nonempty. The argument uses only the completed equality and so also
covers a match with an earlier equality among its prefixes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The tracks and the four pairs are effectively obtained from the input.
All eight words are nonempty. The upper words distinguish $D$ and $F$
from each other and from $A,C$, and the latter two have different lower
words. The two implications reduce the undecidable problem of
Lemma~\ref{tag} to $\pcp(4)$.
\end{proof}

In the Lean development~\cite{lean4}, the theorem
\texttt{distinct\_nonempty\_not\_computable} in the module
\texttt{IndependentEndpointAudit} proves the stronger statement for lists of
four distinct pairs. A solution is a nonempty sequence of indices
and may use an index more than once.

\section*{Acknowledgements}
We used \href{https://chatgpt.com/}{ChatGPT} and
\href{https://agentformers.fi/}{AgentFormers} to help develop and
check the Lean formalization and to prepare the manuscript.

\end{document}